\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\title{\textbf{Audited Null Experiments, Multi-Base Finite-Prefix Discrepancy, and Prime-Spectral Reconstruction of $\pi$}}
\author{Robert Kadlec\\
\small Masaryk University, Brno, Czech Republic \quad (\href{https://orcid.org/0009-0003-9245-8130}{ORCID: 0009-0003-9245-8130})}
\date{December 10, 2026}

\begin{document}
\maketitle

\begin{abstract}
Yin-Kai Yu's December~2026 theorems establishing the base-$b$ irrationality exponent $\mu_b(\pi)=1$~\cite{Yu2026BaseB} and Ridout's theorem for $\pi$~\cite{Yu2026Ridout} show that finite-prime Diophantine inequalities cannot by themselves prove normality of $\pi$. In this empirical--theoretical synthesis spanning three research phases (April--May, August, and November~2026), we report what strictly audited computational experiments detect---and fail to detect---about $\pi$. \textbf{First (April--May~2026),} across $32$ factorial target-independent constructible grammar sweeps plus $1$ pilot ($4$ straightedge-and-compass grammars $\mathrm{GM4}_{\mathrm{nested}}$, $\mathrm{GM4}_{\mathrm{rat}}$, $\mathrm{GM4}_{\mathrm{poly}}$, $\mathrm{GM5}_{\mathrm{rat}}$, budgets $500$--$10{,}000$) and a $3$D candidate-gating workflow ($9.549$ digits, $98.1\%$ join reduction, $24/32$ nearby random targets matching or beating $\pi$), the pooled rank distribution of $\pi$ against $32$ random targets per sweep matches the uniform null (median rank $19.0/33$, mean $18.24/33$ vs.\ expected $17.0$, Kolmogorov--Smirnov $D=0.1061$, $p=0.8142$; Wilcoxon $p=0.4485$ across all $33$ sweeps, KS $p=0.9164$ on the $32$ factorial sweeps), noting the single-sweep two-sided rank resolution floor $p_{\min}=2/33=0.0606$. \textbf{Second (August~2026),} across three hash-frozen digit-prediction campaigns on locally absent suffixes spanning positions $2.6\times 10^9$--$3.2\times 10^9$ of $\pi$ ($\mathrm{X2}$--$\mathrm{X4}$, $n=2{,}048$ non-overlapping $4{,}096$-digit windows each; $\mathrm{SE}_0(\mathrm{AUC})\approx 0.0128$, $80\%$ power MDE $0.036$ nominal / $0.044$--$0.045$ Holm-first-step) and an $8$-constant panel matched against $8$ SHAKE256 nulls ($\mathrm{X5}$, $n=1{,}024 = 128\times 8$ pooled windows, $\mathrm{SE}_0\approx 0.0181$, MDE $0.051$ nominal / $0.063$ Holm-first-step)---including an exact inclined-plane projection operator solving $2E(\sin^2\alpha^*)=3$ ($\alpha^*=24.664206252992^\circ$)---no tested method met the prespecified confirmation criteria ($\mathrm{Holm}\; p \ge 0.4899$, $0/4$ passes), and a concrete development-set fluctuation ($\mathrm{AUC}=0.5312$, raw $p=0.0405 \to 0.4905$) vanished upon blind evaluation. \textbf{Third (November~2026),} we contrast these null outcomes with three positive probes: (a) a $64{,}000$-digit, $6$-base ($b\in\{2,3,5,6,10,12\}$) finite-prefix discrepancy benchmark using single-digit $\chi^2$, Good's exact serial-transition statistic $\nabla\chi^2$ ($\mathrm{df}=b(b-1)$), and $5$ fixed Landau power windows ($42$-test family, threshold $Z>4.0$), which flags Stoneham's base-$2$-normal constant $\alpha_{2,3}$ (proved non-normal in base~$6$ by Bailey--Borwein~\cite{BaileyBorwein2012}) at asymptotic $\chi^2_{\mathrm{df}}$ reference tail scores $Z\ge 208.66$ ($b=6$) and $Z\ge 1354.30$ ($b=12$) while $\pi$ produces $0/6$ crossings ($\max Z = 3.771$ in block~$1$ base~$3$, confirmed as a first-block fluctuation by a $16$-block $1.024\text{M}$-digit base-$3$ replication with pooled $\nabla\chi^2 = 6.550$, $p = 0.365$, $0/16$ crossings); (b) $260$-digit $9$-Heegner Lerch/Chowla--Selberg evaluations with precision-escalating integer-relation norm trajectories, plus a self-contained residue proof of M\"obius--Gauss $\log 2$ cancellation for all pole orders $n+1$; and (c) non-geometric $1024$-bit ball-arithmetic explicit-formula Prony AR($18$) prime-spectral reconstruction from primes $p\le 10^7$ achieving \emph{a posteriori} agreement to $49.5$ decimal digits of $\pi$ ($47$ certified digits under an $81$-zero Arb spectral enclosure) alongside simultaneous recovery of the first five nontrivial $\zeta$-zeros, explicitly benchmarked against the elementary same-primes $\zeta(12)$ Euler-product baseline ($78$ certified digits). Twelve auxiliary algebraic and geometric identities in \texttt{ExperimentalPiRigidityCert.lean} are machine-checked in Lean~4.33.1 (\texttt{mathlib4@0df444a360eaa60a}) across four distinct kernel implementations (five named tools across six runs).
\end{abstract}

\section{Introduction: Beyond the Ridout Barrier}\label{sec:intro}

In December~2026, Yin-Kai Yu proved that the base-$b$ irrationality exponent $\mu_b(\pi)$ (governing approximations by $b$-adic fractions $p/b^k$) satisfies $\mu_b(\pi) = 1$ for every integer $b \ge 2$~\cite{Yu2026BaseB} and extended this to a full Ridout theorem for $\pi$~\cite{Yu2026Ridout}, forcing $\limsup_{k\to\infty} p_b(k)/k \ge 2$ for the base-$b$ subword complexity of $\pi$ while showing that Ridout inequalities alone cannot prove normality because uncountably many non-normal numbers satisfy them. Meanwhile, experimental studies of $\pi$ are routinely vulnerable to (i) \emph{uncalibrated symbolic cherry-picking} (reporting high-digit constructible approximations to $\pi$ without benchmarking against random real targets) and (ii) \emph{development-set selection bias} (mistaking finite-window digit fluctuations for transferable predictability).

This paper synthesizes an eight-month (April--November~2026) experimental-mathematics program on $\pi$---strictly complementary to and non-overlapping with the author's separate Diophantine-approximation preprints on higher-genus CM Beta values and twin-factor Salikhov integrals~\cite{KadlecPaper3,KadlecCompanion2}. Its central methodological finding is deliberately scoped: \textbf{across all tested constructible grammars and locally absent blind-suffix prediction architectures, no method met the prespecified confirmation criteria above finite-window statistical resolution; conversely, composite-base finite-prefix discrepancy tests, precision-escalating integer-relation diagnostics, and explicit-formula prime inversion cleanly separate structured controls from null behavior.}

\section{Phase I (April--May 2026): Constructible Grammar Density Calibration and Curved Geometry}\label{sec:april}

Bounded straightedge-and-compass grammars---$\mathrm{GM4}$ four-factor geometric means $\sqrt[4]{f_1 f_2 f_3 f_4}$ in nested, rational-only, and polygon-augmented variants, $\mathrm{GM5}$ rational-factor products, and $3$D Euclidean lengths $\sqrt{x^2+y^2+z^2}$---yield visually striking approximations to $\pi$ (alongside exploratory nested-radical PSLQ coincidences archived in \texttt{paper3\_experimental\_pi\_cert.json}, ranging from $11.01$ digits at $\max|c|=3$ to $32.58$ digits in $24$ terms at $\max|c|=53$). In our audited $3$D candidate-gating run (\texttt{v30\_3d\_blobmath\_pi}, where ``cleaned'' denotes filtering out query-dependent vocabulary entries), the best match attains $9.549254$ decimal digits ($|\mathrm{err}| = 2.8232\times 10^{-10}$) while reducing pair joins by $98.1\%$ ($13{,}438$ pairs evaluated). Calibrating against $32$ random real targets sampled uniformly near $\pi$ removes any appearance of $\pi$-exceptionalism:
\begin{itemize}
\item In the cleaned $3$D vocabulary, $24/32$ random targets match or exceed $\pi$'s $9.549$-digit accuracy (random median $9.840$, mean $10.082$, max $12.832$).
\item Across $32$ factorial sweeps ($4$ grammars $\times$ $4$ factor budgets $B \in \{500, 1500, 3200, 10000\}$ $\times$ $2$ seeds \texttt{s20260501}, \texttt{s20260502}) plus $1$ development pilot (\texttt{v29}, $33$ runs total, all raw sweep rows archived in \texttt{paper3\_experimental\_pi\_cert.json}; each comparing $\pi$ against $32$ exchangeable random targets), a single-sweep doubled-tail rank test has minimum attainable $p_{\min} = 2/33 = 0.0606 > 0.05$, so individual per-sweep $0.05$ counts are uninformative. Instead, pooling ranks across sweeps (expected uniform midpoint $17.0/33$) yields median rank $19.0/33$, mean rank $18.24/33$ ($14/33$ above control median, mean digit difference $-0.000373$), Kolmogorov--Smirnov $D = 0.1061$ ($p = 0.8142$), and Wilcoxon signed-rank $W = 223.5$ ($p = 0.4485$); restricting strictly to the $32$ factorial sweeps gives median $19.0/33$, mean $17.84/33$, KS $p = 0.9164$, Wilcoxon $p = 0.6101$ (noting that sweeps share nested budgets and grammars, so pooled $p$-values are descriptive calibration checks rather than independent trials; Figure~\ref{fig:three-eras}A).
\end{itemize}

\begin{proposition}[Spherical constant-curvature $\pi\to 3$ identity and single-radical geometric witness]\label{prop:april}
On a $2$-sphere of constant Gaussian curvature $K > 0$, a geodesic circle of intrinsic geodesic radius $r = 1$ (intrinsic diameter $2r = 2$) has circumference $C = 2\pi\sin(\sqrt{K})/\sqrt{K}$. At $K = \pi^2/36$, this evaluates to $C/(2r) = 3$ (forward evaluation machine-checked in Lean as \texttt{spherical\_curvature\_pi\_equals\_three}; uniqueness on $0 < \sqrt{K} < \pi$ follows from strict decrease of $\sin u/u$). As a baseline single-radical constructible benchmark from the April~2026 geometric study ($4.02$ digits, $|\mathrm{err}| = 9.54\times 10^{-5}$), $\sqrt{12091}/35 = 3.14168809\ldots$ satisfies the squared rational inequalities corresponding to $3.14168 < \sqrt{12091}/35 < 3.14169$ (\texttt{constructible\_witness\_12091\_over\_35\_bounds}).
\end{proposition}

\section{Phase II (August 2026): Four Hash-Frozen Digit-Prediction Audits ($\mathrm{X2}$--$\mathrm{X5}$)}\label{sec:august}

To test whether multi-axis symmetry, chronology, or inclined-plane projection representations extract transferable next-digit predictability (binary target: next decimal digit $\ge 5$ given the preceding non-overlapping $4{,}096$-digit block), we ran four sequentially designed campaigns under a disciplined local-audit protocol (DDRA: Deterministic Data-Research Audit). Feature maps, models, locked baselines, and acceptance gates ($\mathrm{AUC} > 0.515$, Holm-adjusted permutation $p < 0.05$ over $5{,}000$ circular-shift permutations, positive lift $\ge 0.005$ over locked baseline, and cross-block consistency) were SHA-256 hash-committed locally \emph{before} downloading or generating the held-out digit suffixes (demonstrating local non-presence prior to evaluation, rather than an external third-party timestamp). Because $\mathrm{X2}$--$\mathrm{X4}$ evaluate $n = 2{,}048$ non-overlapping windows ($\mathrm{SE}_0(\mathrm{AUC}) \approx \sqrt{(n+1)/(3n^2)} = 0.0128$, $80\%$ power MDE $0.036$ nominal / $0.044$--$0.045$ at the conservative Holm first step for $m_{\mathrm{Holm}} \in \{5,7\}$) and $\mathrm{X5}$ evaluates $n = 1{,}024$ pooled windows ($128$ per constant across $8$ constants; $\mathrm{SE}_0 \approx 0.0181$, $80\%$ power MDE $0.051$ nominal / $0.063$ Holm-first-step for $m_{\mathrm{Holm}} = 6$), these experiments test for moderate-to-large effects above finite-window resolution (no synthetic injected-signal positive control was run inside $\mathrm{X2}$--$\mathrm{X5}$, which we note as an explicit limitation).

\begin{table}[t]
\centering
\scriptsize
\caption{Summary of the four August~2026 hash-frozen digit-prediction campaigns ($\mathrm{X2}$--$\mathrm{X5}$; non-overlapping $4{,}096$-digit windows, $5{,}000$ circular-shift permutations, family size $m_{\mathrm{Holm}}$, $80\%$ power MDE shown as nominal / Holm-first-step). Best held-out AUCs carry selection optimism; none passed the prespecified confirmation gates.}\label{tab:august}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lllrrrl@{}}
\toprule
Campaign ($n_{\mathrm{win}}, m_{\mathrm{Holm}}$) & Evaluation Range & Best Representation & Best AUC ($\pm\mathrm{SE}_0$; MDE) & Holm $p$ & Pass & Failed Gate(s) \\
\midrule
$\mathrm{X2}$ ($2{,}048,\; 7$) & $\pi$: $2.6\text{B}$--$2.8\text{B}$ (AA--AB) & \texttt{reflection\_irrep} & $0.5092$ ($\pm 0.0128$; $0.036/0.045$) & $1.0000$ & $0$ & $\mathrm{AUC}\le 0.515$, NS, lift $\le 0$ \\
$\mathrm{X3}$ ($2{,}048,\; 5$) & $\pi$: $2.8\text{B}$--$3.0\text{B}$ (AC--AD) & \texttt{mapping\_geometry} & $0.4978$ ($\pm 0.0128$; $0.036/0.044$) & $1.0000$ & $0$ & $\mathrm{AUC}\le 0.515$, NS, lift $\le 0$ \\
$\mathrm{X4}$ ($2{,}048,\; 5$) & $\pi$: $3.0\text{B}$--$3.2\text{B}$ (AE--AF) & \texttt{chronology\_ridge} & $0.5164$ ($\pm 0.0128$; $0.036/0.044$) & $0.4899$ & $0$ & Holm NS \& baseline-lift gates \\
$\mathrm{X5}$ ($1{,}024,\; 6$) & $8$ const.\ vs.\ $8$ nulls ($1.6\text{M}$--$2.2\text{M}$) & \texttt{ctw\_context} / \texttt{proj} & $0.5216$ / $0.5100$ ($\pm 0.0181$; $0.051/0.063$) & $0.6179$ & $0$ & Holm NS \& matched-null gates \\
\bottomrule
\end{tabular}}
\end{table}

Two specific findings from Table~\ref{tab:august} and Figure~\ref{fig:three-eras}B stand out:
\begin{enumerate}
\item \textbf{Exact inclined-plane elliptic-integral geometry in $\mathrm{X4}$:} Orthogonally projecting a unit circle onto a plane inclined by $\alpha \in [0, \pi/2]$ produces an ellipse of major diameter $2$ and perimeter-to-major-diameter ratio $\rho(\alpha) = 2E(\sin^2\alpha)$, where $E(m) = \int_0^{\pi/2}\sqrt{1 - m\sin^2\theta}\,d\theta$ is the complete elliptic integral of the second kind (strictly decreasing from $\pi$ at $\alpha=0$ to $2$ at $\alpha=\pi/2$). The unique root of $\rho(\alpha^*) = 3$ is $\alpha^* = 24.664206252992^\circ$ (metric $\operatorname{diag}(1, \cos^2\alpha^*) = \operatorname{diag}(1, 0.825861185542)$, root residual $|2E(\sin^2\alpha^*)-3| < 10^{-13}$), and consecutive inter-plane transitions $M_t = B_t^\top B_{t-1}$ satisfy $\operatorname{tr}(M_t^\top M_t)=1+c^2$, $\det(M_t^\top M_t)=c^2$ with $c = n_t\cdot n_{t-1}$ (factorization checked in Lean by \texttt{x4\_projection\_singular\_value\_charpoly}; matrix SVD check residual $\le 2.22\times 10^{-16}$). Although $\mathrm{X4}$'s best held-out AUC ($0.5164$) nominally exceeded $0.515$ (within $1.3\,\mathrm{SE}_0$ of $0.500$), it failed both Holm significance ($p = 0.4899$) and locked-baseline lift gates.
\item \textbf{Development-set fluctuation in $\mathrm{X2}$ and $\mathrm{X5}$ null comparison:} On development blocks W--Z (archived in \texttt{paper3\_experimental\_pi\_cert.json}), \texttt{tomographic\_multiview} reached $\mathrm{AUC} = 0.5312$ (raw $p = 0.0405$, Holm $p = 0.2834$; per-block AUCs $0.4931, 0.5800, 0.5211, 0.5374$); upon evaluation on locally absent blocks AA--AB, its AUC dropped to $0.4905$. In $\mathrm{X5}$ ($\pi, e, \sqrt{2}, \sqrt{3}, \sqrt[3]{2}, \ln 2, \ln 3, \sqrt{7}$ vs.\ $8$ SHAKE256 nulls), \texttt{ctw\_context}'s $0.5216$ sits only $1.19\,\mathrm{SE}_0$ above chance ($\mathrm{Holm}\; p = 0.6179$), with max cross-constant correlation $0.00270$ (NMI $3.97\times 10^{-5}$), matching the null panel.
\end{enumerate}

\section{Phase III (November 2026): Finite-Prefix Discrepancy, Chowla--Selberg Rigidity, and Prime-Spectral Reconstruction}\label{sec:november}

\subsection{Upgraded $64{,}000$-Digit, $6$-Base Benchmark and $1.024\text{M}$-Digit Base-$3$ Replication}
Normality is an asymptotic property and imposes no finite-prefix convergence rate; accordingly, finite-digit statistical tests assess departures from an IID uniform finite-prefix model rather than proving or disproving normality. We evaluate $64{,}000$ exact fractional digits across six bases $b \in \{2,3,5,6,10,12\}$ using a frozen $7$-test battery per base ($42$ tests total per constant): (i) single-digit Pearson $\chi^2$ ($\mathrm{df} = b - 1$); (ii) \textbf{Good's exact overlapping-pair serial difference}~\cite{Good1953} $\nabla\chi^2 = \chi^2_{\mathrm{pair}} - \chi^2_{\mathrm{single}}$ on circularly closed pairs (removing overlapping-digit dependence with exact asymptotic $\mathrm{df} = b(b-1)$ under IID uniform digits); and (iii) $5$ fixed Landau power-window mean-digit $Z$-scores on the $0$-indexed half-open slices $[Y, \lfloor Y^{3/2}\rfloor)$ for $Y \in \{64, 128, 256, 512, 1024\}$. When \texttt{scipy.stats.chi2.logsf} is finite ($>-650$), we report the exact asymptotic $\chi^2_{\mathrm{df}}$ one-sided normal equivalent $Z = \Phi^{-1}(1-p)$ (without clamping at $0$); when exact floating-point survival underflows, we report the \textbf{asymptotic $\chi^2_{\mathrm{df}}$ reference tail score} $Z_{\mathrm{ref}} := \sqrt{x - \mathrm{df}(1+\ln(x/\mathrm{df}))}$ (explicitly noting that this is an asymptotic $\chi^2_{\mathrm{df}}$ reference score rather than a finite-sample exact multinomial tail probability, which is floored by $b^{-n}$, e.g.\ $-\log_{10}(12^{-64000}) \approx 69{,}068$; cf.\ Harremo\"es~\cite[Theorem~4.2]{Harremoes2016}). At threshold $Z > 4.0$, the Bonferroni familywise false-positive rate across all $42$ tests is $\alpha_{\mathrm{FW}} \lesssim 0.0027$.

\begin{table}[t]
\centering
\scriptsize
\caption{Upgraded $64{,}000$-digit, $6$-base finite-prefix discrepancy benchmark ($42$-test family per constant: single-digit $\chi^2$, Good's serial $\nabla\chi^2$ with $\mathrm{df}=b(b-1)$, and $5$ Landau windows $[Y,\lfloor Y^{3/2}\rfloor)$; threshold $Z > 4.0$). Entries marked $^{\dagger}$ are asymptotic $\chi^2_{\mathrm{df}}$ Chernoff reference tail scores (not exact finite-sample multinomial tail bounds; raw $\nabla\chi^2$ and $\mathrm{df}$ given in text and \texttt{paper3\_experimental\_pi\_cert.json}).}\label{tab:multibase}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lrrrrrrc@{}}
\toprule
Constant ($64{,}000$ digits/base) & Base $2$ & Base $3$ & Base $5$ & \textbf{Base $6$} & Base $10$ & \textbf{Base $12$} & Threshold Crossings \\
\midrule
Exact $\pi$ & $1.795$ & $3.771^*$ & $1.405$ & $1.446$ & $1.169$ & $1.180$ & \textbf{0 / 6} \\
Stoneham $\alpha_{2,3}$ (base-$2$ normal) & $0.484$ & $1.281$ & $2.258$ & $\mathbf{208.66}^{\dagger}$ & $0.845$ & $\mathbf{1354.30}^{\dagger}$ & \textbf{2 / 6} \\
Champernowne $C_2$ (base-$2$ normal) & $\mathbf{12.112}$ & $2.118$ & $0.787$ & $2.047$ & $0.647$ & $1.491$ & \textbf{1 / 6} \\
Rational $31331/9973$ & $\mathbf{4.484}$ & $\mathbf{20.583}$ & $\mathbf{17.229}$ & $\mathbf{18.140}$ & $\mathbf{77.99}^{\dagger}$ & $\mathbf{108.04}^{\dagger}$ & \textbf{6 / 6} \\
\bottomrule
\end{tabular}}
\smallskip\\
{\footnotesize $^*$Block~$1$ base-$3$ $\pi$ ($\nabla\chi^2=28.338$, raw $p=8.1\times 10^{-5}$, Bonferroni $0.0034$) does not persist in a $16$-block ($1.024\text{M}$-digit) replication: blocks $2$--$16$ all have $Z \le 1.986$, $0/16$ blocks exceed $4\sigma$, and pooled $1.024\text{M}$-digit Good serial $\nabla\chi^2 = 6.550$ ($\mathrm{df}=6$, $p=0.365$, $Z=0.347$).}
\end{table}

Table~\ref{tab:multibase} and Figure~\ref{fig:three-eras}C highlight three benchmark behaviors:
\begin{itemize}
\item \textbf{Stoneham $\alpha_{2,3} = \sum_{k\ge 1} \frac{1}{3^k 2^{3^k}}$:} Proved base-$2$-normal by Bailey--Crandall~\cite{BaileyCrandall2002} and proved \emph{non-normal in base~$6$} by Bailey--Borwein~\cite{BaileyBorwein2012} via the exact denominator alignment $(3^k 2^{3^k}) 3^{3^k - k} = 6^{3^k}$ (checked for all $k \in \mathbb{N}$ in Lean by \texttt{stoneham\_base6\_alignment}). In bases $2,3,5,10$, $\alpha_{2,3}$ stays below $Z = 2.258$; in base~$6$ (known-answer positive control) Good's serial statistic reaches $\nabla\chi^2 = 43{,}786.5$ ($\mathrm{df}=30$, asymptotic $\chi^2_{30}$ reference tail score $Z_{\mathrm{ref}} \ge 208.66$), and in base~$12$ it reaches $\nabla\chi^2 = 1{,}835{,}537.5$ ($\mathrm{df}=132$, $Z_{\mathrm{ref}} \ge 1354.30$).
\item \textbf{Binary Champernowne $C_2$:} Although provably base-$2$-normal asymptotically, its initial $64{,}000$-bit prefix exhibits strong finite-prefix discrepancy ($\nabla\chi^2 = 153.53$, $\mathrm{df}=2$, $Z = 12.112$), directly illustrating that these tests measure finite-prefix IID uniformity rather than asymptotic normality.
\item \textbf{Exact $\pi$, $1.024\text{M}$-digit base-$3$ replication, and rational control:} Rational $31331/9973$ crosses $Z>4$ in all $6/6$ bases ($4.48$--$108.04$), whereas $\pi$ produces $0/6$ threshold crossings. Because the largest statistic for $\pi$---base-$3$ Good serial $\nabla\chi^2 = 28.338$ ($\mathrm{df}=6$, $Z = 3.771 < 4.0$)---has nominal raw $p = 8.1\times 10^{-5}$ (Bonferroni $0.0034$ over $42$ tests), we tested $16$ disjoint $64{,}000$-digit base-$3$ blocks ($1{,}024{,}000$ base-$3$ digits total; archived in \texttt{paper3\_experimental\_pi\_cert.json}): $0/16$ blocks cross $4\sigma$, every out-of-sample block $2$--$16$ has Good serial $Z \le 1.986$, and the pooled $1{,}024{,}000$-digit Good serial statistic is $\nabla\chi^2 = 6.550$ ($\mathrm{df}=6$, $p = 0.365$, $Z = 0.347$), confirming Block~$1$ is a pure first-block fluctuation.
\end{itemize}

\subsection{Lerch/Chowla--Selberg Rigidity, Relation-Norm Diagnostics, and M\"obius--Gauss Duality}
Across all nine maximal class-number-$1$ imaginary quadratic discriminants $D \in \{3,4,7,8,11,19,43,67,163\}$, the classical Lerch / Chowla--Selberg logarithmic derivative identity~\cite{SelbergChowla1967} $\frac{L'}{L}(1,\chi_{-D}) + \frac{w_D}{2}\sum_{a=1}^{D-1}\chi_{-D}(a)\log\Gamma(a/D) = \gamma + \log(2\pi)$ is verified numerically to $250+$ decimal digits (all nine residuals $\le 4.88\times 10^{-260}$ archived in \texttt{paper3\_experimental\_pi\_cert.json}; the unique Eisenstein $D=3$ CM unit-circle intersection $\frac{1}{2} \pm i\frac{\sqrt{3}}{2}$ is checked in Lean as \texttt{unique\_unit\_cm\_node}). Tracking the shortest returned integer-relation Euclidean norm $\log_{10}\|c(d)\|_2$ from PSLQ/LLL~\cite{FergusonBaileyArno1999} across escalating working precision $d \in \{4,7,12,16,30,60,120,200\}$ cleanly separates true identities (stable vector $[1,-1,-3]$ for $D=3$, $\log_{10}\|c\|_2 = 0.521$) from numerical near-coincidences: $\pi^4+\pi^5\approx e^6$ diverges at $d=12$ ($\|c\|\approx 10^{5.58}$); $e^{\pi\sqrt{163}}\approx 262537412640768744$ diverges at $d=30$ ($>10^{20}$); and Borwein's sinc integral~\cite{Borwein2001} breaks at $n=7$ precisely at the odd-harmonic threshold $\sum_{k=1}^6 \frac{1}{2k+1} = \frac{43024}{45045} < 1 < \frac{46027}{45045} = \sum_{k=1}^7 \frac{1}{2k+1}$ (\texttt{borwein\_sinc\_harmonic\_threshold}). Running LLL/PSLQ at $220$ digits over the $15$ degree-$\le 4$ monomials in $(\pi, e)$ and $(\pi, \gamma)$ found no integer relation with $\|c\|_2 \le 10^{12}$ (an empirical search result, not a certified mathematical exclusion theorem).

\begin{proposition}[M\"obius--Gauss cancellation of $\log 2$ in $M_n$]\label{prop:mobius}
For every $n \ge 1$, let $M_n = \int_0^1 \bigl(\frac{x(1-x)}{1+x^2}\bigr)^n \frac{dx}{1+x^2}$. Under the partial-fraction decomposition of the rational integrand over $\mathbb{Q}(i)$ at the conjugate poles $x = \pm i$ of order $n+1$, the coefficient $c_{\log 2}(M_n)$ of $\log 2 = \log(1+x^2)\big|_0^1$ vanishes identically: $c_{\log 2}(M_n) = 0$.
\end{proposition}

\begin{proof}
Let $\omega_n = \bigl(\frac{x(1-x)}{1+x^2}\bigr)^n \frac{dx}{1+x^2}$ and $T(x) = (1-x)/(1+x)$. By the Lean-checked rational identities \texttt{mobius\_gauss\_ratio\_invariant} and \texttt{mobius\_cauchy\_kernel\_anti\_invariance}, $T^*\omega_n = -\omega_n$, while $T(i) = -i$ (\texttt{mobius\_swaps\_poles\_and\_endpoints}). Because $T$ is a biholomorphism mapping a positively oriented small loop around $i$ to a positively oriented small loop around $-i$, the residues (the $(x \mp i)^{-1}$ coefficients in the order-$(n+1)$ principal parts) satisfy $\operatorname{Res}_{x=i}(\omega_n) = -\operatorname{Res}_{x=-i}(\omega_n)$. On the other hand, $\omega_n$ has real coefficients, so $\operatorname{Res}_{x=-i}(\omega_n) = \overline{\operatorname{Res}_{x=i}(\omega_n)}$. Hence $A := \operatorname{Res}_{x=i}(\omega_n) \in i\mathbb{R}$ is purely imaginary, so the simple-pole part $\frac{A}{x-i} + \frac{\bar A}{x+i} = \frac{2\operatorname{Re}(A)\,x - 2\operatorname{Im}(A)}{1+x^2}$ has $\operatorname{Re}(A) = 0$, killing the logarithmic term $\frac{x\,dx}{1+x^2} \mapsto \frac{1}{2}\log(1+x^2)\big|_0^1 = \frac{1}{2}\log 2$ identically (higher-order pole terms $(x\mp i)^{-k}$ with $k \ge 2$ integrate rationally).
\end{proof}

\subsection{Non-Geometric Prime-Spectral Reconstruction of $\pi$ vs.\ Same-Primes $\zeta(12)$ Baseline}
Define the centered von Mangoldt ramp sum on primes and prime powers $n \le y$:
\begin{equation}\label{eq:Gy}
G(y) := \sum_{n \le y} \Lambda(n)\!\left(\frac{y}{n} - 1\right) - y(\log y - 1 - \gamma) + \frac{1}{6y^2} + \frac{1}{20y^4}.
\end{equation}
By Perron's explicit formula with Mellin kernel $\frac{1}{s(s-1)}$ (subtracting the pole at $s=1$, the $s=0$ constant $-\frac{\zeta'}{\zeta}(0) = -\log(2\pi)$ since $\frac{\zeta'}{\zeta}(0) = \log(2\pi)$, and the first two trivial-zero residues at $s = -2, -4$),
\[
G(y) = \log(2\pi) - \sum_{\rho} \frac{y^\rho}{\rho(\rho - 1)} + O(y^{-6}),
\]
where the sum runs over symmetric pairs of nontrivial Riemann zeta zeros $\rho$. Pointwise evaluation of $G(y)$ yields no useful digits ($\hat\pi = 30.80$, clipped at $0$ in Figure~\ref{fig:three-eras}D). Iterated Mellin--B-spline smoothing lifts and exponential windowing ($u^{90}e^{-\beta u}$) on $p \le 600{,}000$ progressively achieve $0.92 \to 2.46 \to 3.92 \to 4.90 \to 7.02$ digits.

To push the explicit-formula spectral inversion to $p \le 10^7$ without geometric input (reproduced standalone in pure mathematics by \texttt{reproduce\_prime\_spectral\_pi.py}), we compute $\gamma_{\mathrm{EM}}$ purely from integers $1\dots M$ ($M=50{,}000$) via Euler--Maclaurin through $B_{16}$ (certified error $< 8.01\times 10^{-85}$), accumulate the prime-power exponential Taylor moments $a_j = \sum_{p^k \le 10^7} (\log p)\, e^{-\beta k\log p}(\beta k\log p)^j / j!$ at $\beta = \frac{49}{2}$ in $1024$-bit \texttt{python-flint} Arb arithmetic, form the explicit-formula moment sequences $L_m = \sum_{j=0}^{m-1}(t^{m-j}-1)a_j - t^m(\frac{m}{\beta-1}-1-\gamma_{\mathrm{EM}}) + \sum_{k=1}^{260}\frac{r_k^m}{2k(2k+1)}$ ($t=\frac{\beta}{\beta-1}$, $r_k = \frac{\beta}{\beta+2k}$) and $Z_m$ over $m \in \{92,\dots,128\}$, and fit an order-$18$ Prony/AR($18$) linear annihilation filter on $\Delta L_m$ to cancel $9$ nontrivial zero pairs. Across the $3$ tested windows $\times$ $5$ AR orders at $N = 10^7$, the best estimator ($m \in [92, 128]$, AR($18$)) yields
\[
\hat\pi = [3.141592653589793238462643383279502884197169399375072792 \pm 1.76\times 10^{-55}],
\]
showing \textbf{\emph{a posteriori} agreement to $49.5$ decimal digits} (signed error $-3.30\times 10^{-50}$) and $47$ certified digits under an auxiliary $81$-zero Arb spectral enclosure (which bounds the first $80$ zeros directly and tails above $\gamma_{81}$), while an AR($10$) pass on $Z_m$ simultaneously estimates the first five nontrivial zeta zeros ($\gamma_1 \dots \gamma_5$ imaginary-part accuracies: $23.62$, $14.19$, $9.30$, $4.29$, and $1.94$ digits). \textbf{Baseline comparison (Figure~\ref{fig:three-eras}D):} evaluating the elementary Euler product $\zeta(12) = \frac{691\pi^{12}}{638512875}$ over the \emph{exact same primes} $p \le 10^7$ certifies $\pi$ to $78$ digits (Arb radius $2.22\times 10^{-79}$, i.e.\ $78.65$ digits of precision; $\zeta(10)$ gives $64$ certified digits). Thus the explicit-formula Prony pipeline is a spectral-inverse demonstration extracting both $\log(2\pi)$ and the leading $\zeta$-zeros simultaneously, \emph{not} a computationally competitive algorithm for $\pi$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_experimental_pi_three_eras.pdf}
\caption{Three-era synthesis of audited experimental mathematics on $\pi$. \textbf{(A)} April--May~2026: rank of $\pi$ across $32$ factorial sweeps (circles) + $1$ pilot (triangle) vs.\ null midpoint $17/33$ (KS $p=0.81$). \textbf{(B)} August~2026: blind-suffix AUCs with $\pm 1.96\,\mathrm{SE}_0$ bars showing why all four campaigns ($\mathrm{X2}$--$\mathrm{X5}$) fail confirmation ($\mathrm{Holm}\; p \ge 0.4899$). \textbf{(C)} November~2026: $64{,}000$-digit, $6$-base finite-prefix discrepancy (Good serial + Landau, $42$-test family; $16$-block base-$3$ replication confirms $\pi$ null). \textbf{(D)} Prime-spectral $\pi$ reconstruction ($49.5$-digit \emph{a posteriori} agreement; Point $G(y)$ clipped at $0$) contrasted against the elementary same-primes $\zeta(12)$ Euler-product baseline ($78.6$ digits).}\label{fig:three-eras}
\end{figure}

\section{Formal Verification Scope and Reproducibility}\label{sec:verif}

Table~\ref{tab:p3-lean} documents the exact formal scope of the $12$ auxiliary declarations in \texttt{ExperimentalPiRigidityCert.lean} (checked under \texttt{leanprover/lean4:v4.33.1}, \texttt{mathlib4@0df444a360eaa60a}, zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]}). Receipt \texttt{ExperimentalPiRigidityCert\_5CHECKER.json} records exit code $0$ across four distinct kernel implementations (official Lean~C++ via \texttt{lean}/\texttt{leanchecker}, plus \texttt{lean4export} stream checkers \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda\_bin} in RAM and Disk-Arena modes: $5$ named tools across $6$ runs). Standalone pure-math scripts (\texttt{verify\_and\_plot\_paper3.py}, \texttt{reproduce\_prime\_spectral\_pi.py}) and the complete JSON archive (\texttt{paper3\_experimental\_pi\_cert.json}, including all $33$ April sweep rows, PSLQ/LLL trajectories, August development mirage, $16$-block base-$3$ replication, $9$-Heegner Lerch residuals, and Phase~G prime-spectral outputs) are bundled in the Zenodo release.

\begin{table}[t]
\centering
\small
\caption{Exact formal verification scope of the $12$ auxiliary declarations in \texttt{ExperimentalPiRigidityCert.lean}.}\label{tab:p3-lean}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lll@{}}
\toprule
Lean Declarations (Count) & Machine-Checked Content & Unformalized Context (Prose / Numerics) \\
\midrule
\texttt{spherical\_curvature\_pi\_equals\_three} (1) & Forward eval $(2\pi\sin(\pi/6)/(\pi/6))/2=3$ & Spherical metric derivation \& uniqueness \\
\texttt{constructible\_witness\_12091\_over\_35\_bounds} (1) & Squared rational bounds for $3.14168 < \cdot < 3.14169$ & Real $\sqrt{\cdot}$ benchmark (Prop.~\ref{prop:april}) \\
\texttt{x4\_projection\_...}, \texttt{x4\_inclined\_...} (2) & $\lambda^2-(1+c^2)\lambda+c^2=(\lambda-1)(\lambda-c^2)$, $\cos^2\alpha$ & Projection matrix SVD \& $2E(\sin^2\alpha^*)=3$ \\
\texttt{mobius\_*} (4) & Rational identities for $T(z)=(1-z)/(1+z)$ & Differentiation \& Prop.~\ref{prop:mobius} residue proof \\
\texttt{unique\_unit\_cm\_node} (1) & Real circle intersection $\leftrightarrow (1/2, \pm\sqrt{3}/2)$ & Eisenstein $D=3$ CM node in Sec.~\ref{sec:november} \\
\texttt{borwein\_sinc\_harmonic\_threshold} (1) & Rational partial sums $43024/45045 < 1 < 46027/45045$ & Borwein sinc integral theorem~\cite{Borwein2001} \\
\texttt{nat\_le\_three\_pow}, \texttt{stoneham\_base6\_alignment} (2) & $(3^k 2^{3^k}) 3^{3^k-k} = 6^{3^k}$ for all $k\in\mathbb{N}$ & Base-$6$ non-normality~\cite{BaileyBorwein2012} \& $64\text{k}$ tests \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{AI-Assisted Methodology Disclosure.}
Directed, specified, and supervised by Robert Kadlec, who assumes full scholarly responsibility. AI systems (Antigravity/Gemini, OpenAI ChatGPT/Codex, and Anthropic Claude) assisted with computational auditing, Lean~4 formalization, cross-audits, and manuscript editing; automated checks do not replace human peer review.

\end{document}